\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}

\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\diag}{\operatorname{diag}}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Bounded Frobenius columns for inhomogeneous Picard--Fuchs equations},pdfauthor={Santiago Pineda Montoya and Vedran Menđušić}}
\title[Bounded Frobenius columns]{Bounded Frobenius columns for inhomogeneous Picard--Fuchs equations}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent Researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Vedran Men{\dj}u\v{s}i\'c, Independent Researcher, Croatia}
\date{}
\makeatletter
\let\OriginalAuthors\@setauthors
\def\@setauthors{\OriginalAuthors\par\nobreak\smallskip
  \centerline{\normalfont\small\itshape Research Manuscript}}
\makeatother
\begin{document}

\begin{abstract}
We study the inverse problem for a relative period in a fixed Eichler coordinate. Boundedness of a Frobenius column becomes a simultaneous interpolation condition on the Fourier coefficients of its source. For a quadratic Hecke recurrence we classify the scalar solutions in every positive order. At unequal positive slopes an exceptional solution exists precisely for a resonant ratio of the two roots and a single nonzero chain of coefficients. Outside this resonance the smallest possible growth order is exactly the smaller Newton slope. For specified scalar columns of smaller slope $k$, including equal slopes, restriction to the units has exact nonnegative order $\max(0,k-1)$. We also compare monomial and cyclotomic substitutions. In all cases two copies of the homogeneous block admit a bounded companion construction. For the three-loop banana the Eisenstein source and a related cuspidal source distinguish the information determined by the differential equation from the choice of a regulator constant.
\end{abstract}
\maketitle
\section{The inverse problem}
A period specified by a Picard--Fuchs operator, an inhomogeneous term and initial data is a solution of a differential equation. To ask what can be recovered arithmetically, we first fix a coordinate, a lift of Frobenius and a frame. We study a setting in which the residual ambiguity and the obstruction to existence admit an exact description.

Normalize $v_p(p)=1$, $v_p(0)=+\infty$ and $|x|_p=p^{-v_p(x)}$ for a fixed prime $p$. Put $D=q\,d/dq$, $Vv=v(q^p)$ and fix a positive integer $h$. The substitution $V$ acts entrywise. Call the indices $p^s d$ for $s\ge0$ and fixed $p\nmid d$ a chain. Suppose the equation after division by a homogeneous period is
\begin{equation}\label{eq}
 D^h v=b(q)=\sum_{n\ge1} b_nq^n,\qquad b_n\in\Zp .
\end{equation}
Such a coordinate need not exist for a general period. Write $J$ for the $h$ by $h$ nilpotent block with ones on the superdiagonal and $e_i$ for the standard vectors. Put
\[
 U_i=\sum_{n\ge1}\frac{b_n}{n^{h-i+1}}q^n,\quad U=(U_i)_{1\le i\le h},\quad
 A=\begin{pmatrix}J&e_h b\\0&0\end{pmatrix}.
\]
Then $DU=JU+e_h b$. The solution with value $c$ at zero has derivative vector $U+ce_1$. A quotient-preserving formal Frobenius is a matrix
\begin{equation}\label{F}
 F=\begin{pmatrix}P&z\\0&1\end{pmatrix}\in\mathrm{GL}_{h+1}(\Qp[[q]]),
 \qquad DF=AF-pF\,VA .
\end{equation}
Boundedness of $z$ means that every coefficient has valuation at least $-C$ for one constant $C$. This is stronger than convergence on the open unit disc.

\begin{theorem}\label{main}
Suppose $b_1$ is a unit and, for every $d\ge1$ prime to $p$,
\begin{equation}\label{hecke}
 b_{p^s d}=a b_{p^{s-1}d}-\varepsilon p^h b_{p^{s-2}d}
 \quad(s\ge1),\qquad b_{d/p}=0 ,
\end{equation}
where $a\in\Zp$ and $\varepsilon\in\Zp^\times$. Write $\alpha,\beta$ for the roots of $X^2-aX+\varepsilon p^h$, in order of increasing valuation. A bounded column exists exactly in the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $a$ is a unit.
\item $0<k=v_p(a)<h/2$, $\beta/\alpha=p^{h-2k}$, and $b_d=0$ for every $d>1$ prime to $p$.
\end{enumerate}
In case \textup{(i)} the block $P$ is unique. In case \textup{(ii)} a polynomial determining $P$ is fixed up to its last $k$ coefficients. In either case a fixed admissible block leaves one free constant in the column. With two copies of the homogeneous block a bounded column always exists for the paired sources $b,Vb$.
\end{theorem}

For $h=3$ and rational integral Hecke eigenvalues of weight four, the exceptional case is excluded by the usual archimedean bound. Theorem~\ref{opt} quantifies the failure of boundedness by the least order of a functional in a Mahler basis. The distinction between one block and two concerns the fixed formal model.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=6mm and 9mm]
\node[inside] (a) {Source in an Eichler coordinate};
\node[inside,right=of a] (b) {Interpolation on every chain};
\node[result,right=of b] (c) {Scalar block or obstruction};
\node[outside,below=of a] (d) {Quadratic Hecke relation};
\node[inside,below=of b] (e) {Pair of sources $b,Vb$};
\node[result,below=of c] (f) {Bounded companion column};
\draw[arr] (a)--(b);\draw[arr] (b)--(c);\draw[arr] (d)--(b);
\draw[arr] (d)--(e);\draw[arr] (e)--(f);
\end{tikzpicture}
\caption{Two uses of the Hecke relation. Neither path specifies the value at the cusp.}
\end{figure}
\section{Normal form and interpolation}
The first step is independent of the Hecke condition. Write $D_h=\diag(1,p,\ldots,p^{h-1})$.
\begin{lemma}\label{normal}
All solutions of \eqref{F} are of the form
\[
 P=D_h\sum_{j=0}^{h-1}c_jJ^j,\qquad
 z=U-PVU+\lambda e_1,\qquad c_0\ne0 ,
\]
where $c_j,\lambda\in\Qp$. Put $P_*(X)=p^h\sum_{j=0}^{h-1}c_j X^j$. The column is bounded precisely when there is a constant $C$ such that
\begin{equation}\label{cond}
 v_p\big(b_{p^s d}-P_*(p^{s-1}d)b_{p^{s-1}d}\big)\ge hs-C
\end{equation}
for all $s\ge1$ and all positive integers $d$ prime to $p$.
\end{lemma}
\begin{proof}
The operator $X\mapsto JX-pXJ$ is nilpotent as a sum of commuting nilpotents. Comparing positive degrees in $DP=JP-pPJ$ shows that $P$ is constant. Since $JD_h=pD_hJ$, the matrix $D_h^{-1}P$ commutes with $J$ and is a polynomial in $J$. Direct substitution gives the displayed column. The difference of two columns satisfies $Dw=Jw$ and thus lies in $\Qp e_1$. For $n=p^s d$ with $s\ge1$,
\[
 [q^n]z_1=\frac{b_n-P_*(n/p)b_{n/p}}{n^h}.
\]
At an index prime to $p$ the coefficient is $b_n/n^h$. For $i<h$ the upper right block of \eqref{F} reads
\[
 z_{i+1}=Dz_i+pP_{i,h}Vb .
\]
The extra term has bounded coefficients since $P$ is constant and $b$ integral. Multiplication of a coefficient by its index is $p$-adically contractive. Induction proves the assertion for every entry, also with the polynomial growth bound of Section~6.
\end{proof}

\begin{proposition}\label{unique}
Suppose for some $d$ prime to $p$ the valuations of $b_{p^s d}$ are bounded above for all sufficiently large $s$. At most one $P$ admits a bounded column.
\end{proposition}
\begin{proof}
Divide \eqref{cond} by $b_{p^{s-1}d}$. The ratios determine the values of $P_*(p^{s-1}d)$ up to error of valuation $hs-O(1)$. The limit first gives the constant term. After subtracting terms of lower degree and dividing by $(p^{s-1}d)^j$, the error has valuation at least $hs-j(s-1)-O(1)$, tending to infinity for $j<h$. Induction determines every coefficient.
\end{proof}
One chain can detect uniqueness. Existence requires a uniform estimate on all chains. For example $b=q$ gives a polynomial column for every admissible $P$ and every $\lambda$. Even fixing the regular solution with $v(0)=0$ and requiring it to be Frobenius fixed leaves every $P$ possible, with $\lambda=0$.

\section{Classification in all orders}
Under \eqref{hecke} put $u_s=b_{p^s}/b_1$, $u_{-1}=0$, $u_0=1$. Then $b_{p^sd}=u_s b_d$ and
\begin{equation}\label{det}
 u_s^2-u_{s-1}u_{s+1}=(\varepsilon p^h)^s .
\end{equation}
The determinant is $1$ at $s=0$. Substituting for $u_{s+1}$ and using $u_s-au_{s-1}=-\varepsilon p^h u_{s-2}$ multiplies the preceding determinant by $\varepsilon p^h$.

\subsection{Ordinary case}
Assume $a$ is a unit. The root $\alpha$ is a unit and $\beta=\varepsilon p^h/\alpha$. Since $u_s-\alpha u_{s-1}=\beta^s$, the unique block and the first component are
\begin{equation}\label{ord}
 P=\frac{\alpha}{p^h}D_h,\qquad
 z_1=\lambda+\sum_{p\nmid d}\frac{b_d}{d^h}
              \sum_{s\ge0}(\varepsilon/\alpha)^s q^{p^s d}.
\end{equation}
Indeed this satisfies Lemma~\ref{normal} and Proposition~\ref{unique} applies at $d=1$. For integral $\lambda$ the column is integral. The ratio $b_{p^s}/b_{p^{s-1}}$ determines $\alpha$ modulo $p^{hs}$.

\subsection{Equal slopes}
If $v_p(a)\ge h/2$, including $a=0$, the recurrence implies $v_p(u_s)\ge hs/2$. Suppose \eqref{cond} holds. In \eqref{det} replace one factor $u_s$ and the factor $u_{s+1}$ by their predictions from \eqref{cond} with $d=1$. The main term becomes
\[
 u_su_{s-1}\big(P_*(p^{s-1})-P_*(p^s)\big).
\]
Its valuation is at least $hs-h/2+s-O(1)$. The errors have valuation at least $hs+h(s-1)/2-O(1)$. Both exceed $hs$ for large $s$, contradicting \eqref{det}. This argument includes a repeated root.

\subsection{Unequal positive slopes}
Let $0<k=v_p(a)<h/2$ and put $e=h-2k$. Substitution of $X=p^k Y$ and Hensel lifting give roots in $\Qp$ with valuations $k$ and $h-k$. For $\rho=\beta/\alpha$ one has $v_p(\rho)=e$, $v_p(u_s)=ks$ and
\begin{equation}\label{ratio}
 \frac{u_s}{u_{s-1}}=\alpha+(\alpha-\beta)\frac{\rho^s}{1-\rho^s},
\end{equation}
by $u_s=(\alpha^{s+1}-\beta^{s+1})/(\alpha-\beta)$. On each fixed chain with $b_d\ne0$, \eqref{cond} forces
\[
 P_*(p^{s-1}d)=u_s/u_{s-1}+O(p^{(h-k)s-C_d}).
\]
Since $e<h-k$, comparison on the chain $d=1$ gives constant coefficient $\alpha$ and zero coefficients in degrees $1,\ldots,e-1$. Dividing the difference from $\alpha$ by $p^{e(s-1)}$ shows that $(\rho/p^e)^s$ converges. A convergent sequence of powers of a unit has nonzero limit, so its consecutive ratio is one. Thus $\rho=p^e$.

The coefficient of degree $e$ is now $(\alpha-\beta)p^e\ne0$. Another nonzero chain would require $d^e=1$ in $\Qp$, impossible for an integer $d>1$. On the single chain, \eqref{ratio} is the evaluation at $X=p^{s-1}$ of
\[
 R(X)=\alpha+(\alpha-\beta)\frac{p^e X^e}{1-p^e X^e}.
\]
Precisely the polynomials $P_*$ of degree $<h$ agreeing with $R$ through degree $h-k-1$ work. Necessity follows by taking the first unequal coefficient. For sufficiency the remaining error has valuation at least $(h-k)(s-1)-O(1)$, and multiplication by $u_{s-1}$ restores $hs-O(1)$. This proves the scalar claims of Theorem~\ref{main}.

\begin{example}
For $h=3$, $\varepsilon=1$ and $a=p(1+p)$ one gets $\alpha=p$, $\beta=p^2$ and $P_*(X)=p+(p-p^2)pX+cX^2$ with arbitrary $c\in\Qp$, provided only the initial chain is present. Adding a second chain with $b_d=1$ kills every choice. For $a\in\Z$ with $|a|\le2p^{3/2}$ the resonance would give $\alpha^2=p^2$ and $|a|=p(1+p)>2p^{3/2}$. Thus for a rational weight-four eigenform of trivial character satisfying the standard bound, scalar boundedness is equivalent to ordinarity.
\end{example}
\section{A companion construction}
For a series $f$ with zero constant term write $U(f)$ for the column of primitives defined after \eqref{eq}. Set
\[
 T=\begin{pmatrix}a&-\varepsilon p^h\\1&0\end{pmatrix},\quad
 \mathcal U=\binom{U(b)}{U(Vb)},\qquad
 \mathcal P=p^{-h}T\otimes D_h .
\]
\begin{proposition}\label{comp}
In the system with homogeneous block $I_2\otimes J$ and single source column $(e_h b,e_h Vb)^{\rm t}$ in block notation, the pair
\[
 \mathcal P,\qquad \mathcal Z=\mathcal U-\mathcal P V\mathcal U
   =\binom{U(b^{[p]})}{0},\qquad
 b^{[p]}=\sum_{p\nmid d}b_dq^d
\]
gives an invertible formal Frobenius with integral column.
\end{proposition}
\begin{proof}
One has $U(Vf)=p^{-h}D_h VU(f)$. Thus the two sources left after subtraction are $b-aVb+\varepsilon p^hV^2b$ and zero. The first equals $b^{[p]}$ by \eqref{hecke}, so division by powers of the index preserves integrality. The homogeneous equation follows from $JD_h=pD_hJ$. The proof of Lemma~\ref{normal} now verifies horizontality. The determinant of $T$ is nonzero.
\end{proof}
This completes Theorem~\ref{main}. In the nonordinary, nonresonant case two blocks are minimal among systems made of copies of this fixed block, with first source $b$ and a single fixed quotient. The construction changes the extension by adjoining the second source. A geometric Frobenius on the original extension would require an independent comparison.

More generally suppose $b-\sum_{i=1}^r a_i V^i b=b^{[p]}$ with $a_r\ne0$. Use the companion matrix with first row $(a_1,\ldots,a_r)$ and ones on the subdiagonal, and the sources $b,Vb,\ldots,V^{r-1}b$. The same proof gives the column $(U(b^{[p]}),0,\ldots,0)^{\rm t}$. This only gives an upper bound for the number of copies needed.

\section{Two sources associated with the three-loop banana}
Write $q=e^{2\pi i\tau}$, $\eta_j=\eta(j\tau)$ and
\[
 t=\left(\frac{\eta_2\eta_6}{\eta_1\eta_3}\right)^6,\qquad
 \Theta=\frac{\eta_1^4\eta_3^4}{\eta_2^2\eta_6^2}.
\]
For the equal-mass integral $I$ of Bloch, Kerr and Vanhove \cite{bkv}, the Eichler parametrization \cite{shv} takes the form
\[
 I(-64t)/\Theta=7\zeta(3)+24E(q),\qquad
 D^3 E=g=\frac{E_4(q)-E_4(q^2)-9E_4(q^3)+9E_4(q^6)}{240},
\]
where $E(0)=0$ and $E_4$ is the usual weight-four Eisenstein series with constant term one.
\subsection{The Eisenstein column}
For $p\ge5$ the divisor sum formula for $E_4$ gives \eqref{hecke} for $b=24g$, $a=1+p^3$, $\varepsilon=1$, $h=3$. Hence
\[
 P=\diag(p^{-3},p^{-2},p^{-1}),\qquad
 z_1=\lambda+24\big(E(q)-p^{-3}E(q^p)\big).
\]
The positive powers of $q$ are forced by boundedness. To select the constant one needs a comparison. In the Tate frame with the cone operator $1-p^{-3}\varphi$, inserting the half-period normalization of the zeta class gives
\begin{equation}\label{reg}
 \lambda=7L_p(3,\omega^{-2}),
\end{equation}
where $\omega$ denotes the Teichm\"uller character. Indeed the Coleman logarithmic value at one is $L_p(3,\omega^{-2})/(1-p^{-3})$ \cite[Eq.~2.2]{fur}, and one multiplies by $1-p^{-3}$ in that cone. Equation \eqref{reg} uses the identification of the normalized field class as an input. The passage from a family of Eisenstein classes to a syntomic representative involves the geometric comparison studied in \cite{bk}. For the singular symbol and the comparison on the three-banana pencil see \cite{PG20}. This local calculation cannot supply a cycle or identify the full nearby regulator.

\subsection{The cuspidal column}
Consider instead $b=f_6(q)+8f_6(q^2)$, $f_6=(\eta_1\eta_2\eta_3\eta_6)^2$. The weight-four space of cusp forms in level six is one-dimensional. At $p\ge5$ the two summands satisfy \eqref{hecke} with $a=[q^p]f_6$, $h=3$ and $\varepsilon=1$. The resulting first coordinate in the ordinary case is
\[
 z_1=\lambda+\sum_{p\nmid d}\frac{b_d}{d^3}\sum_{s\ge0}\alpha^{-s}q^{p^sd}.
\]
Here there is no asserted identification of $\lambda$ with a special value. In the nonordinary case the scalar criterion fails. For this source one can also exclude resonance directly since $b_2=6\ne0$. Proposition~\ref{comp} supplies a bounded column after adjoining $Vb$.
For a concrete comparison take $p=5$. The coefficients of $g$ at $1,5,25$ are $1,126,15751$, and all three coefficients of $E-5^{-3}VE$ at these indices are one. For the cusp form $a=6$ and $\alpha=13006\bmod5^6$. The two columns propagate differently along a chain.

\section{The optimal growth of a scalar column}
Failure of boundedness raises a quantitative question. How large must the denominators of the best scalar column be? For $r\ge0$ call a column of order at most $r$ if
\begin{equation}\label{growth}
 \sup_{n\ge0}\frac{\|[q^n]z\|_p}{(n+1)^r}<\infty,
\end{equation}
using the maximum norm and the usual real size of $n+1$. The triangular identity in Lemma~\ref{normal} reduces this test to the first entry.

\begin{theorem}\label{opt}
Under the hypotheses of Theorem~\ref{main}, put $k=\min(v_p(a),h/2)$. The least order attainable by a scalar block is $k$, except in case \textup{(ii)} of that theorem, when it is zero. The minimum is attained over $\Qp$.
\end{theorem}
\begin{proof}
At unequal slopes take $P_*=\alpha$. For $p\nmid d$ the coefficient of $q^{p^s d}$ in the first entry is
\[
 \frac{b_d}{d^h}\left(\frac{\beta}{p^h}\right)^s .
\]
It has valuation at least $-ks$ uniformly in $d$. In the exceptional case one instead uses the polynomial of Section~3.

Assume $0<k<h/2$ and suppose \eqref{growth} holds for $r<k$. On each fixed nonzero chain it gives
\[
 P_*(p^{s-1}d)=u_s/u_{s-1}+O(p^{(h-r-k)s-C_d}).
\]
The precision exponent $h-r-k$ strictly exceeds $e=h-2k$. Equation~\eqref{ratio} forces $\rho=p^e$ by the coefficient extraction of Section~3. The degree-$e$ coefficient excludes any second nonzero chain. Hence case \textup{(ii)} is necessary for improvement.

At equal slopes $v_p(u_s)\ge hs/2$. The choice $P_*=1$ thus gives order at most $h/2$. If $r<h/2$ were possible, the numerator of \eqref{cond} on $d=1$ would have valuation at least $(h-r)s-O(1)$. In \eqref{det} the main term of the equal-slope argument still has valuation at least $hs-h/2+s-O(1)$. Each error has valuation at least $(h-r)s+h(s-1)/2-O(1)$, strictly greater than $hs$ for large $s$. This is impossible.
\end{proof}
For the weight-four cusp source of Section~5 the answer at a nonordinary prime is therefore $1$ or $3/2$. A trace $a=0$ gives order $3/2$, independently of the sign of the local determinant. Adjoining a second source as in Proposition~\ref{comp} restores order zero.

\subsection{An additive distribution}
For $r\ge0$ take the completion of the polynomials in the norm
\[
 \left\|\sum d_n\binom{x}{n}\right\|_r=\sup_n (n+1)^r|d_n|_p.
\]
A first column entry $z_1=\sum m_n q^n$ defines the continuous functional $\sum d_n\binom{x}{n}\mapsto\sum d_n m_n$ on this space exactly when \eqref{growth} holds. Necessity follows by testing on the basis. Conversely the terms tend to zero since $(n+1)^r|d_n|_p\to0$ in the completion. At $r=0$ Mahler's theorem \cite{mah} identifies this space with the continuous functions on $\Zp$, so the functional is a bounded measure. The constant $\lambda$ adds $\lambda\delta_0$.

In the unequal-slope case take $P_*=\alpha$ and $\lambda=0$. Let $\nu$ have Mahler moments $b_d/d^h$ for $p\nmid d$ and zero otherwise. Define $\mathcal D\binom{x}{n}=\binom{x}{n/p}$ when $p\mid n$ and zero otherwise. If $\mu$ is the functional of the first column entry, then
\[
 \mu=\nu+(\varepsilon/\alpha)\mathcal D^*\mu .
\]
The identity follows on each basis vector from \eqref{ratio} or directly from $u_s-\alpha u_{s-1}=\beta^s$. Iteration gives $\mu=\sum_{j\ge0}(\varepsilon/\alpha)^j(\mathcal D^*)^j\nu$ in the topology of evaluation on the completed test space of order $k$. Indeed the $j$-th term uses only indices $p^jd$ with $d$ prime to $p$, and its value is bounded by the norm of the tail starting at $p^j$. This also proves uniqueness with zero total mass.

This construction identifies the formal variable $q$ with a Mahler variable. Multiplication by $p$ on the additive group induces $q\mapsto(1+q)^p-1$ on its transform. Our operator uses $q\mapsto q^p$. The two agree modulo $p$ but already their linear coefficients differ in characteristic zero. A comparison with a cyclotomic $L$-function therefore requires more than the growth estimates, in contrast to settings where an interpolation law is given in advance \cite{pollack}.

\section{Changing to the cyclotomic substitution}
There is nevertheless a precise gain when the two substitutions are compared. Write $\Phi(q)=(1+q)^p-1$, and denote by $[p]_*$ pushforward by $x\mapsto px$ on the additive group. In the Mahler variable it acts by composition with $\Phi$. All distributions below are on $\Zp$.

\begin{theorem}\label{gain}
Assume unequal slopes, $p$ odd and $b_1$ a unit. Use the root choice $P_*=\alpha$, even in case \textup{(ii)}, with column constant zero. Let $M$ be the series of $\mu$, $c=\varepsilon/\alpha$, and form
\[
 B(q)=M(q)-cM(\Phi(q)),\qquad
 R(q)=M(\Phi(q))-M(q^p).
\]
Then $B$ and $R$ have order at most $\max(0,k-1)$. For $k\ge1$ and $s\ge0$ one has the exact formula
\[
 v_p([q^{p^{s+1}-p+1}]R)=1-(k-1)s .
\]
Thus $B$ has least nonnegative order $\max(0,k-1)$. At $k=1$ it is the transform of a bounded measure even when the chosen scalar column has order one. At $k=0$, $R$ is divisible by $p$ in $\Zp[[q]]$.
\end{theorem}
\begin{proof}
Write $\Phi=q^p+pV_0$ with $V_0\in q\Zp[q]$ and $[q]V_0=1$. If $n=p^sd$, $p\nmid d$, the $j$th term of $\Phi^n-q^{pn}$, $1\le j\le n$, is
\[
 p^j\binom nj q^{p(n-j)}V_0^j .
\]
The scalar has valuation at least $s+j-v_p(j)$ and the degree lies between $n$ and $pn$. Multiplying by $[q^n]M=c^s b_d/d^h$ gives the order bound, as $p^s\le n$. The identity $B=\nu(q)-cR$, with $\nu(q)$ the transform of $\nu$, gives the bound for $B$.

For the displayed coefficient only $p^s\le n\le p^{s+1}-p+1$ can enter. In particular $v_p(n)\le s$. If $j\ge2$ then $j-v_p(j)\ge2$ for odd $p$, so those terms have strictly larger valuation when $k\ge1$. For $j=1$ the only possibility is $n=p^s$, giving $p^{s+1}c^sb_1$. This proves the equality. When $k>1$ the bounded transform $\nu(q)$ cannot cancel the unbounded subsequence in $cR$.
\end{proof}

\begin{corollary}\label{onunits}
In the unequal-slope case $k=1$ the restriction of this column distribution to $\Zp^\times$ extends to a bounded measure. Its twisted values at every nontrivial finite-order multiplicative character $\chi$ are given by the measure $B$ on the units. For any $p^r$-th root of unity $\zeta$,
\[
 M(\zeta-1)=\sum_{j=0}^{r-1}c^j B(\zeta^{p^j}-1).
\]
\end{corollary}
\begin{proof}
The distribution identity is $\mu=B+c[p]_*\mu$, writing $B$ for its measure. On locally polynomial functions supported on the units the last summand vanishes. These test functions belong to the space of Section~6. Indeed a locally constant function is a finite linear combination of $x\mapsto\xi^x$ over a finite extension with $\xi$ of $p$-power order. The Mahler coefficients of these functions are $(\xi-1)^n$ and multiplication by a polynomial preserves exponential decay by the two-term formula for $x\binom xn$. Local constants are dense in the continuous functions for the uniform norm. The extension follows and the last formula is telescoping, using $M(0)=0$.
\end{proof}

The restriction can be tested without knowing a global cycle. In particular, if $\zeta$ is a primitive $p$-th root and $k=1$, the only indices contributing at valuation $1/(p-1)$ to $M(\zeta-1)$ are $1$ and $p$. For $s\ge2$ the lower bound $p^s/(p-1)-s$ is strictly greater. Writing $\pi=\zeta-1$ and using $\pi^{p-1}/p\equiv-1\bmod\pi$ gives
\[
 \frac{M(\zeta-1)}{\pi}\equiv b_1(1-pc)\pmod{\pi}.
\]
If $pc\not\equiv1\bmod p$, the measure on the units is nonzero. Indeed $B(\zeta-1)=M(\zeta-1)$, $B(0)=0$ and $x\mapsto\zeta^x-1$ vanishes on $p\Zp$. This construction is intrinsic to the chosen coordinate and root. No interpolation formula for modular critical values is assumed.

\subsection{Exact order on the units}
The comparison above gives a bounded measure at smaller slope one. A restriction argument also yields the exact order at higher slopes and at equal slopes. The order on the units is measured after extension by zero to $\Zp$.

\begin{theorem}\label{exactunits}
For unequal slopes take $P_*=\alpha$, even in the resonant case. For equal slopes take $P_*=1$. Let $\mu$ be the functional of the corresponding first entry. Under the hypotheses of Theorem~\ref{main}, the least nonnegative order of $\mu|_{\Zp^\times}$ is
\[
 \max(0,k-1),\qquad k=\min(v_p(a),h/2).
\]
In particular for weight four the equal-slope column has order $1/2$ on the units.
\end{theorem}
\begin{proof}
Set $m_n=\mu(\binom xn)$ and let $w_n$ be the moments of $x\mu$. For $n>0$ the explicit coefficient formulas give
\[
 v_p(m_n)\ge -k v_p(n)-C,\qquad
 w_n=n m_n+(n+1)m_{n+1}.
\]
In the equal-slope case this uses $v_p(u_s-u_{s-1})\ge k(s-1)$. Hence $x\mu$ has order at most $r=\max(0,k-1)$.

Write $\chi$ for the unit indicator. Multiplication by $\chi$ and by $\chi/x$ (extended by zero) preserves each of the test spaces above. Indeed the Mahler coefficients $a_j$ of $\chi$ satisfy $v_p(a_j)\ge j/(p-1)-1$ for $j\ge1$ by the filter of $p$-th roots of unity. The coefficients of $\chi/x$ are
\[
 c_j=\sum_{i>j}(-1)^{i-j-1}a_i/i .
\]
Indeed the bound on $a_i$ gives exponential decay even after division by $i$. Put $f(x)=\sum c_j\binom xj$. The identity
$x\binom xj=j\binom xj+(j+1)\binom{x}{j+1}$ gives
$[\,\binom xj\,](xf)=j(c_{j-1}+c_j)=a_j$ for $j>0$, with zero constant coefficient. Hence $xf=\chi$. Continuity on $p\Zp$ forces $f(0)=0$. Products of two binomial basis elements of indices $i,j$ have integral coefficients and degree at most $i+j$. Since $1+i+j\le(1+i)(1+j)$, the norm is submultiplicative. Applying $\chi/x$ to $x\mu$ proves the upper bound.

Suppose $k>1$. Infinitely many $s$ satisfy $v_p(m_{p^s})\le-ks+C'$ for a fixed constant $C'$. At unequal slopes this follows from the exact chain formula. At equal slopes pass to a finite extension and choose $\gamma$ of valuation $k$. The normalized chain $u_s/\gamma^s$ has integral companion matrix with unit determinant. Since $u_0=1$, every consecutive pair has a unit entry. Whenever $u_{s-1}/\gamma^{s-1}$ is a unit, $v_p(u_s-u_{s-1})=k(s-1)$. This yields the claim.

For such $s$ set $n=p^s-1$. Then $v_p(w_n)=-rs+O(1)$ since the first summand $n m_n$ is bounded. We check that restricting $x\mu$ to the units preserves this estimate. By finite differences,
\[
 \chi(x)\binom xn=\sum_{j\ge0}
 \binom{n+j}{j}(\Delta^j\chi)(n)\binom{x}{n+j},
 \qquad \Delta f(y)=f(y+1)-f(y).
\]
The $j=0$ term gives $w_n$. For $j\ge1$ the binomial coefficient has valuation at least $s-v_p(j)$, by factoring out $p^s/j$. The same root filter gives $v_p((\Delta^j\chi)(n))\ge j/(p-1)-1$. Since $n+j+1\le p^s(1+j)$, the valuation of the $j$th contribution is at least
\[
 -rs+s-C''+j/(p-1)-v_p(j)-r\log_p(1+j).
\]
The last three terms are bounded below independently of $s,j$. For large $s$ the tail cannot cancel $w_n$. Thus $\chi x\mu$ has order at least $r$ and multiplication by $x$ cannot increase order. This proves the lower bound for $\chi\mu$.
\end{proof}

\begin{corollary}[Affine changes of the Mahler variable]\label{affine}
Let $a_0\in\Zp^\times$ and $b_0\in p\Zp$. Replacing the transform $M(q)$ by
$(1+q)^{b_0}M((1+q)^{a_0}-1)$ preserves its least nonnegative order both globally and on the units.
\end{corollary}
\begin{proof}
The substitution is pushforward by $x\mapsto a_0x+b_0$, by expanding $(1+q)^{a_0x+b_0}$. The pullback of $\binom xn$ is an integer-valued polynomial on $\Zp$ of degree $n$. Its binomial coefficients are finite differences at zero and are integral. Its norm in Section~6 is at most $(1+n)^r$. The inverse affine map gives the reverse bound by the same argument. Thus pullback is isometric on every completion. Both maps preserve the units, so the same applies after restriction.
\end{proof}
This concerns the transform of a given distribution. Recomputing a connection after a change of Eichler coordinate is a separate operation.

The exponent depends on the choice of block. In the single-chain resonant case a different scalar polynomial gives order zero everywhere. At trace zero and $h=3$ the half-order result precludes a bounded measure even after restriction for the stated choice $P_*=1$.

\section{Boundary values, cycles and measures}
Suppose a $p$-adic boundary value $c_p$ has been specified and the regular section $U+c_pe_1$ is required to be Frobenius fixed. By Lemma~\ref{normal} this is equivalent to
\[
 \lambda=(1-c_0)c_p,\qquad c_0=P_{11}.
\]
For \eqref{reg} the corresponding value is $7L_p(3,\omega^{-2})/(1-p^{-3})$. The complex number $7\zeta(3)$ alone does not specify $c_p$. For $c_0=1$ the condition forces $\lambda=0$ and leaves $c_p$ free.

More generally, a monic differential operator $\mathcal L$ over a specified differential field $K$ defines a cyclic connection. Changing the lift of a particular solution by an element of $K$ changes its source by an element of $\mathcal L(K)$. The inhomogeneous term therefore gives a class in $K/\mathcal L(K)$ for this fixed presentation. Boundary data select a section when the initial value problem is well posed. In the frame of \eqref{F}, translation by $d e_1$ changes the constant by $(1-c_0)d$. An integral lattice, an admissible filtration, the choice of a Chow cycle and comparison maps are additional data. Even the identification of an ambient motive cannot be inferred from a single scalar pairing, since one may add a direct summand on which the chosen functional vanishes.

A finite set of moments also leaves ambiguity. For an integer $m\ge0$ choose $m+2$ distinct points of $\Zp^\times$. The evaluation matrix for powers $0$ through $m$ has a nonzero kernel vector over $\Qp$. Clearing denominators produces a nonzero integral atomic measure with those moments zero. In the ordinary case a reconstructed root does enter a pre-existing modular-symbol construction. For integral inputs $c_1,c_2$, the expression
\[
 u^{-d}\left(c_1-p^{h-1}u^{-1}c_2\right),\qquad d\ge0,
\]
is $1$-Lipschitz on $\Zp^\times$. Indeed inversion and taking nonnegative integer powers preserve congruences there. Replacing $u=\alpha$ by $b_{p^s}/b_{p^{s-1}}$ retains precision $p^{hs}$ uniformly in $d$. Compatibility across residue discs still needs the symbol relations. The integral cusp conditions in \cite{PG21} supply a concrete instance of such extra data.

\section{Code and reproducibility}
The manuscript, its LaTeX source and the accompanying computational material are archived together at Zenodo, DOI \href{https://doi.org/10.5281/zenodo.25935177}{10.5281/zenodo.25935177}. The archive README lists the scripts and gives the commands for reproducing the checks.

The scripts \texttt{verify.py}, \texttt{growth.py} and \texttt{cyclotomic.py} use the Python standard library and exact arithmetic. They test the two modular expansions through degree 800, ordinary lifting and the triangular matrix identity in orders one through six. Additional tests check the determinant obstruction, the resonant polynomial and the failure on a second chain. Finally the companion identity is tested at ordinary, equal-slope and unequal-slope parameters. The growth check tests the scaled moment identity on unit chains and exact growth on alternate terms at trace zero. The cyclotomic test extracts coefficients by inclusion and exclusion for four primes. Run with assertions enabled.

The input from the literature is the modular description of the banana and the comparison theory cited above. The classification concerns boundedness in a prescribed frame. The companion construction is a formal consequence of the Euler recurrence. A global overconvergent Frobenius or a signed measure at a nonordinary prime would require additional arguments.
\section{Open questions}
Beyond Corollary~\ref{affine}, which changes of Eichler coordinate preserve the least order on the units when the connection is recomputed? Can the bounded restrictions in slope one be identified, after a geometric comparison, with modular-symbol measures? In the equal-slope case, does a pair of signed distributions recover the scalar column with the prescribed source and boundary constant?

\end{document}